\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Real homotopy at a fixed integral motive and regular self-maps of affine cubics}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}\newcommand{\R}{\mathbb R}\newcommand{\Q}{\mathbb Q}\newcommand{\A}{\mathbb A}\newcommand{\OO}{\mathcal O}\newcommand{\SH}{\mathrm{SH}}

\newcommand{\SL}{\mathrm{SL}}\newcommand{\Sper}{\operatorname{Sper}}\newcommand{\cof}{\operatorname{cofib}}
\definecolor{ink}{HTML}{184A61}\definecolor{accent}{HTML}{99612A}
\title[Real homotopy and the kernel of motivization]{Real homotopy at a fixed integral motive and regular self-maps of affine cubics}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Over a number field, extra paired suspensions of prescribed real
complexes occur on smooth affine cubics with a fixed integral motive
exactly when their reduced mod-two homology vanishes. The choices
at the real places are independent. The models have a common
unstable étale motivic homotopy type and agree over the finite
integral adeles. Over every perfect field each compact spectrum
of zero integral motive is, up to suspension, a retract of the
cofiber of one regular self-map of a smooth rational affine cubic.
The map acts as the identity on the motive and becomes polynomially
homotopic to the identity over a multiquadratic extension. Degree
three is optimal over orderable fields. We realize finite families
on one cubic and coherent diagrams indexed by finite posets.
\end{abstract}
\maketitle
\tableofcontents

\section{The mod-two criterion}
We study how much geometry can disappear on passing to an integral
motive. For pairs of cubic models over a number field the obstruction
to the prescribed real summands is precisely mod-two homology.
For self-maps over perfect fields, Theorem~\ref{th:single}
realizes every compact spectrum of zero motive up to suspension
and retract. Theorem~\ref{th:diag} treats whole diagrams.

\begin{theorem}\label{th:real}
Let $K$ be a number field with at least one real place. Prescribe a finite nonempty list
$T_{a,v}$ of connected finite pointed CW complexes at each real place $v$, including a
baseline index $0$ with $T_{0,v}=*$. Fix $m=4u-1$, $u\ge1$. The following are equivalent.
\begin{enumerate}
\item $\widetilde H_*(T_{a,v};\F_2)=0$ for all $a,v$.
\item There are smooth affine cubic hypersurfaces $Y_a/\OO_K$ with mutually isomorphic integral Voevodsky motives of the generic fibres and
\[
 Y_a(K_v)\simeq W_v\vee\Sigma^b T_{a,v}\vee\Sigma^{b+m}T_{a,v}
\]
for common finite $W_v$ and a common $b$. The gap $b-\max_v\dim W_v$ can be made arbitrarily large.
\end{enumerate}
In (2) the generic fibres also represent isomorphic pointed objects of the \emph{unstable
étale $\mathbb A^1$-homotopy category} over $K$. All models become isomorphic as schemes
over $\widehat{\OO}_K=\prod_{v\text{ finite}}\OO_v$ and over the ring of integers of a
common totally imaginary finite extension. They have rational factorial geometric fibres,
satisfy strong approximation off infinity, and lift all integral congruences. Each extra
summand may in particular carry any finite abelian group of odd order as its sole reduced
integral homology group.
\end{theorem}

\begin{figure}[htbp]
\centering
{\renewcommand{\arraystretch}{1.22}\begin{tabular}{@{}lc@{}}\toprule Summand in the real locus & Degree with reduced homology $\mathbb Z/3$\\\midrule
$\Sigma^b M(\mathbb Z/3,n)$ & $b+n$\\
$\Sigma^{b+m}M(\mathbb Z/3,n)$ & $b+m+n$\\\bottomrule\end{tabular}}
\caption{Take $T=M(\mathbb Z/3,n)$, $n\ge1$, with its reduced integral homology in degree $n$. Its cellular boundary is multiplication by three, an isomorphism modulo two. It meets the criterion while contributing a detectable integral class in each of the two displayed degrees.}\label{fig:moore}
\end{figure}

The condition concerns the full difference from the baseline. A single integral homology
group alone does not determine the mod-two group in the same degree, because the preceding
degree can contribute through $\operatorname{Tor}$.

\section{Integral similarities of the four-square form}
Put $q(x)=x_0^2+x_1^2+x_2^2+x_3^2$, the norm of the Hamilton quaternion order. Over any
ring, left multiplication by $h$ has
\[
              M_h^tM_h=q(h)I_4,\qquad M_{\bar h}M_h=q(h)I_4.
\]
Thus a unit norm gives an invertible similarity of $q$, and applying the same matrix on
$u$ blocks gives a similarity of the sum $q_u$ of $4u$ squares.

\begin{lemma}\label{lem:norm}
Let $D$ be a positive rational integer divisible by $10$. For a number field $L$ and
$r\in\OO_L[1/D]^\times$, if $r$ is positive at every real place of $L$, some quaternion
$h\in(\OO_L[1/D])^4$ has $q(h)=r$.
\end{lemma}
\begin{proof}
The Hasse--Schilling norm theorem gives a quaternion over $L$ of norm $r$: the Hamilton
algebra is ramified at the real places and has no other global sign condition
\cite[Thm.~14.7.4]{Voight}. At each finite place away from $D$, the residue characteristic
is odd and $r$ is a unit. Every nonzero residue is a sum of two squares, by the
finite-field norm from the quadratic extension, or by the split norm when $-1$ is square.
At least one of the two variables is nonzero; Hensel lifting gives an integral quaternion
of norm $r$ there.

The norm-$r$ variety, using its rational point, is a translate of the norm-one group. This
simply connected group satisfies strong approximation off the archimedean places and
places of $D$: a place above $5$ is split since $-1$ is square in $\Q_5$
\cite[Thm.~28.5.3]{Voight}. The product of the integral norm-$r$ sets outside $D$ is
nonempty and open in the restricted product (the chosen order is maximal at almost all
places). Approximating in that open gives the stated integral quaternion. The same norm
theorem locally gives $q(h)=r$ over any nonarchimedean completion, without a sign
restriction.
\end{proof}

\section{The geometric realization}
We first construct centres with a common lower summand. Write
$S^{A,B}=S_s^{A-B}\wedge\mathbb G_m^{\wedge B}$ and regard a
finite complex as a constant simplicial space.

\begin{lemma}\label{lem:centres}
For a finite list of connected pointed finite complexes $T_j$ there
are smooth affine cubic hypersurfaces $X_j/\Z$ with pointed
Nisnevich motivic splittings over $K$
\[
 (X_j,x_j)\simeq V\vee(S^{A,B}\wedge T_j).
\]
For $t=A-B$ the common real realization admits a finite CW model
of dimension at most $t-g$ for any prescribed gap $g$.
\end{lemma}
\begin{proof}
Model the $T_i$ by simplicial complexes $K_i$ with the same $n$
vertices, adding pendant edges as necessary. For $S\subseteq[n]$
put $D_S(K)=K|_S*\Delta([n]\setminus S)$. In list $j$ take
$D_S(K_j)$ when $n-|S|$ is even, and all $D_S(K_i)$ for $i\ne j$
when it is odd. For any proper $J\subsetneq[n]$, toggling a vertex
outside $J$ pairs the even and odd supersets of $J$. Thus each
$K_i|_J$ occurs equally often across the lists among the restrictions
with $J\subseteq S$. All other restrictions are cones. On the full
vertex set only $K_j$ contributes.

Here is the geometric implementation. Use a block $\A^k$ at each
vertex. For a complex $D$ take the open $U_D$ where the set of
zero blocks is a face. Its complement is cut out by the products
of one coordinate from each block outside a facet, for all choices
of coordinates and facets. Place these complements at distinct
coordinate unit vectors in a selector space $\A^r$, one per list
entry. The lists have the same size. Write $Z$ for their disjoint
union in $P=\A^{kn+r}$. Form the complement of $Z\times0$ in
$P\times\A^h$ with $h\ge2$. To realize it up to an affine
bundle by a cubic, compute generators by multiplication circuits.
For each product $LM$ use $a-L,b-M,ab-c$ with three fresh variables
and use $c$ thereafter. Include the final outputs and pad by
coordinates set to zero. Take the dot product of this row with
free multipliers equal to one. Changing to error coordinates and
subtracting their multiples from the outputs identifies the
omitted scheme with $Z\times0$, with common $h$ after padding.
Each invertible entry gives an affine-bundle chart. The basepoint
can be taken above a padding coordinate equal to one.

Put $d=h+r$. The two opens according as the point misses $Z$ or
its $h$ coordinates are nonzero as a tuple give the join of
$P-Z$ with $\A^h-0$, hence $S^{2h,h}\wedge(P-Z)$.
Excision splits $P/(P-Z)$ over the disjoint selector points. The
term at $D$ is $S^{2r,r}\wedge\Sigma_s U_D$ by the product
quotient formula. Using one of the available suspensions gives
$\bigvee_D S^{2d,d}\wedge U_D$. The polyhedral product splitting
\cite[Cor.~4.6]{Horn} for $(\A^k,\A^k-0)$ now gives
\[
 \bigvee_D\ \bigvee_{\varnothing\ne J\subseteq[n]}
 S^{2d+(2k-1)|J|+1,\,d+k|J|}\wedge |D|_J ,
\]
where $|D|_J$ means the realization of the induced subcomplex.
The preceding cancellation leaves one varying term. Its real
shift is $t=d+(k-1)n+1$. The other terms have dimension at most
$t-(k-1)+\max_i\dim K_i$, proving the gap.
\end{proof}

\begin{proof}[Geometric construction for Theorem~\ref{th:real}]
Apply Lemma~\ref{lem:centres} to all labels at all places and to
the point. Enlarge the ambient spaces by affine factors to equalize
dimensions.
We use the integral quaternion similarities of Lemma~\ref{lem:norm}.
Choose $\delta_v\in\OO_K$ positive at $v$ and negative at every other real place, by weak
approximation, and put $\delta_*=-1$. Use one chamber for each pair $(v,j)$; in model $a$
put level $\delta_v$ at $j=j(a,v)$ and $\delta_*$ at all remaining chambers of that $v$.
Thus the multiset of levels is independent of the model. Each chamber has smooth
characteristic-zero centre
\[
       X_j\times Q_\delta,\qquad Q_\delta=\{x_1^2+\cdots+x_{4u}^2=\delta\}.
\]
Use separate blocks, selector coordinates and pinned zeros.
The centres are disjoint smooth complete intersections of equal
codimension, with trivial normal bundles. Include $Ds=1$, with
$D$ divisible by $2,5$ and all primes under the divisors of the
levels. To obtain one cubic, write the centre equations as the
outputs of a circuit. Replace each product $LM$ by three equations
$a-L,b-M,ab-u$ with fresh variables and use $u$ thereafter.
Adjoin spare coordinates set to zero and pad the output row $f$
with zeros to a common length. The equation $w\cdot f=1$ is cubic.
Changing to the three error coordinates at each gate is triangular.
Subtract their multiples from the outputs, changing the multipliers
dually. The resulting projection is an affine bundle over the
complement of the centre with all error coordinates zero.

For $R=\widehat{\OO}_K$ or the integers of a totally imaginary
extension, the ratio of two levels at a fixed chamber is a quaternion
norm over $R[1/D]$. Left multiplication gives a similarity $M$.
Its stabilization $\operatorname{diag}(M,M^{-1})$ on the block and
a spare zero block is elementary, so it lifts factor by factor along
$R[s]\to R[1/D]$. The lifted map identifies the centre ideals.
For two generating rows $f,g$ of that ideal the elementary changes
\[
 (f,0)\longrightarrow(f,g)\longrightarrow(0,g)
\]
induce inverse changes on multipliers. This works over the whole
product ring. Affine-bundle charts and Chow localization give
rational factorial geometric fibres. For approximation, two spare coordinates and their
multipliers give split pairs $u_1v_1+u_2v_2$ independent of the
remaining polynomial. At each constrained finite place perturb
$(u_1,u_2)$ to a nonzero vector. Clear denominators by a scalar
supported on the constrained primes (take principal powers of
their ideals), scaling the two multipliers by the complementary
power for the total degree. Let $I$ be the ideal with local valuation
the lesser valuation of the two scaled $u_i$ there and zero elsewhere.
Approximate all coordinates modulo $JI$, with $J$ supported there
and deep enough for the original precision. Choose $u_1\ne0$ and
avoid the other primes dividing it when choosing $u_2$ by the
Chinese remainder theorem. Then $(u_1,u_2)=I$, so the error in
$JI=u_1J+u_2J$ can be removed by corrections in $J$ to the two
multipliers. Rescale. Integral approximations require no scaling,
and smoothness lifts the initial congruences.

Over $K$, purity and a spare simplicial suspension give a pointed Nisnevich splitting
\[
 (Y_a,y_a)\simeq \bigvee_{v,j} S^{2c-1,c}\wedge(X_j\times Q_{\delta(a,v,j)})_+ .\tag{1}\label{eq:outer}
\]
Indeed the complement of the centre in affine space has suspended cofiber the wedge of its
Thom spaces, by excision at the disjoint smooth centres and their trivial normal bundles.
More explicitly, if the initial codimension is $c_0$, the cofiber of the initial
complement in affine space is both its simplicial suspension and the wedge of
$S^{2c_0,c_0}\wedge(X_j\times Q_\delta)_+$. Adding $h$ zero coordinates to the centre
changes the complement to its smash with $S^{2h,h}$ by the two-open join.

Take $c=c_0+h$. We may choose $h$ as large as needed to retain several spare simplicial
suspensions. The cubic projects to the final complement as a Zariski locally trivial
affine-space bundle. At a real place precisely one chamber has nonempty real centre, with
$Q_{\delta}(K_v)\simeq S^m$. The suspension splitting of $S^m_+$ gives the two terms in
the theorem with $b=c-1+t$. The lower summand consists of the sphere terms and the two
suspensions of the common part of $X_j(K_v)$. Choose the gap for $X_j$ larger than the
requested gap plus $m$.
\end{proof}

\section{Étale descent of the unstable equivalence}
\begin{proof}[Descent of the unstable equivalence]
After one simplicial suspension $X_{j,+}$ splits as its based part and a sphere.
Distribute smash over wedges in \eqref{eq:outer} using a spare suspension. The terms from
$V$ and the sphere agree in the two models by a permutation of the common multiset of
levels. It remains to compare terms
\[
  P_j\wedge Q_{\delta,+},\qquad P_j=S^{b',c'}\wedge T_j
\]
for different levels of the same chamber, with $b'-c'$ arbitrarily large. Under (1) in the
theorem, the reduced integral homology of $T_j$ is finite of odd order. Twice the identity
under the pinch map of $\Sigma_s T_j$ induces doubling in homology and hence is an
equivalence of pointed topological spaces, since the suspension is simply connected. As a
constant simplicial equivalence this remains true motivically.

With at least two spare suspensions, pointed mapping spaces out of $P_j\wedge
Q_{\delta,+}$ are double loop spaces on which doubling is an equivalence. The same holds
over every field extension. In particular their homotopy groups in every degree are
uniquely 2-divisible.

Let $L/K$ be a multiquadratic Galois extension containing $i$ and a square root of the
ratio between the two levels. Scalar multiplication by this root is an isomorphism $f$ of
the two quadrics over $L$. Its conjugates differ by a sign. The map $-I$ is pointed
$\mathbb A^1$-homotopic to the identity on $Q_{\delta,+}$ over $L$: identify each block of
four squares with the determinant on $2\times2$ matrices.

Left multiplication on each block by $-I_2\in\mathrm{SL}_2$ preserves the quadratic form
and is joined to the identity by a product of polynomial elementary paths. Hence the class
of $1\wedge f$ is invariant under $G=\operatorname{Gal}(L/K)$.

In the pointed étale motivic category, Čech descent along $L/K$
identifies the mapping space over $K$ with the homotopy fixed
points of the mapping space $Z$ over $L$. Indeed restriction to
the slice site preserves $\mathbb A^1$-local objects. The invariant
component of $1\wedge f$ is simple by translation in a grouplike
double loop space. Its Postnikov obstructions vanish since
\[
 H^i(G,\pi_j Z)=0\qquad(i>0,\ j\ge1)
\]
by averaging over the $2$-group $G$. We obtain compatible lifts at
every stage. Spaces are Postnikov complete and homotopy fixed points
commute with limits, so the invariant component contains a descended
map. It is an equivalence because it is one on the étale cover.
\end{proof}

\section{A splitting in ordinary stable motivic homotopy}
\begin{proof}[Conclusion of the proof of Theorem~\ref{th:real}]
Write $\iota_v$ for the inclusion of a finite odd-torsion spectrum supported at the real
place $v$ into $\SH(K)$, by Lemma~\ref{lem:kernel}. We claim the stronger splitting
\[
 \Sigma^\infty_{\mathbb P^1}Y_{a,+}\simeq
 \Sigma^\infty_{\mathbb P^1}Y_{0,+}\ \vee \bigvee_{v\mid\R}\iota_v\big(\Sigma^b\Sigma^\infty T_{a,v}
                     \ \vee\ \Sigma^{b+m}\Sigma^\infty T_{a,v}\big).
 \tag{2}\label{eq:stable}
\]
Here $v\mid\R$ means the real places. To prove this, consider the stable $P_j$ terms
above. Two is invertible on them, so they split by the complementary idempotents $h/2$ and
$1-h/2$ in $GW(K)[1/2]$, with $h$ the hyperbolic plane. On the first summand the level is
immaterial. Indeed transfer the invariant stable isomorphism over $L$ and divide by
$[L:K]$. Restriction of this averaged map is the original one, by the restriction-transfer
formula.

Restriction detects the two inverse identities on the first summand: the trace form acts
there by its rank, since $h\langle u\rangle=h$ for every unit $u$, and a nondegenerate
form diagonalizes. This argument uses finite étale transfer on stable maps and the
projection formula. It preserves all common terms.

On the complementary summands Bachmann's real étale equivalence identifies the spectrum
with its tuple of ordinary real realizations, since these summands are already
$\rho$-local \cite{Bac}. The level $\delta_*$ contributes zero at every real place. A
level $\delta_v$ contributes only at $v$, where the quadric is a sphere. At each place the
baseline places its positive level on the point label, so its corresponding reduced $T$ is
zero; every inactive level has empty real quadric.

Each model has exactly one positive chamber at that place and the common terms have
already been paired by their levels. These are precisely the extra summands on the right
of \eqref{eq:stable}; the shifts follow either from \eqref{eq:outer} or from its real
realization. The extra spectra have zero integral motive. We obtain isomorphisms of the
integral motives, with compatibility under every field extension, and the split map given
by inclusion in \eqref{eq:stable} induces an isomorphism after smashing with every
oriented motivic ring spectrum: quadratic degrees act on its unit by rank, killing the
minus summands. The same split map becomes an equivalence after $\eta$-completion, since
$\eta$ acts invertibly on every extra summand.

Conversely the ordinary integral motive at a real embedding determines mod-two singular
homology of the real points: reduce coefficients and use the real realization of geometric
motives \cite[Prop.~3.10]{Ruimy}. Cancel the common $W_v$ in the homology formula against
the baseline, degree by degree. Any nonzero reduced mod-two homology group of $T_{a,v}$
would increase the dimension of a real homology group, which proves necessity.
\end{proof}

\begin{corollary}\label{cor:retract}
For every compact motivic spectrum $E$ of zero integral motive over a number field, there
are two smooth affine cubics as above and a split map between their motivic suspension
spectra whose cofiber is $\Sigma^b E\vee\Sigma^{b+m}E$ for some common shift $b$ and any
prescribed $m=4u-1$. In particular $E$ is a desuspended retract of that single cofiber.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:kernel}, $E$ is given by finitely many finite odd-torsion spectra at the real
places. After sufficiently many common suspensions, each is the reduced suspension
spectrum of a connected finite pointed complex, by representing finitely many stable cell
attachments after enough suspensions (finite spectra have finite CW models). Their reduced
mod-two homology vanishes. Apply \eqref{eq:stable}, absorbing the preliminary suspension
into $b$. With no real places the kernel is zero and the identity map suffices.
\end{proof}
Taking the Moore space of order $p^a$ for any odd prime $p$ shows that every such place
and prime remains indispensable even in these geometric realizations. More generally any
finite $p$-primary stable attaching data can be prescribed in the real summands with the
entire pointed unstable étale motivic type fixed.

\section{One regular self-map over a perfect field}
The preceding split map realizes two shifted copies over number
fields. To represent an arbitrary compact object by a regular
endomorphism we instead attach a matrix of determinant one to each
point of a centre. Its degree can be selected independently on
clopen sets of orderings.

Write $M$ for the functor from stable motivic spectra to integral Voevodsky motives, $X_k=\Sper k$ for the Harrison space of orderings, and $S/N$ for the cofiber of multiplication by $N$ on the ordinary sphere spectrum. The real stalk of a spectrum means its image at an ordering under real étale realization. For a compact $E$ with $M(E)=0$, its real stalks form a finite list of finite odd-torsion spectra, one on each part of a finite clopen partition of $X_k$ (Lemma~\ref{lem:kernel}). Thus one has to place finitely many ordinary spectra on an algebraic variety and make a single endomorphism select the appropriate spectrum at each ordering. In the cubic equation below, the smooth centre carries the topology and a two-by-two matrix gives the selection by its real degree. A spectrum is supported at a place and prime when its mod-prime homology there is nonzero.

\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Input & Geometric conclusion\\\midrule
One compact $E$ of zero motive & A regular endomorphism of one smooth affine cubic, with its entire real cofiber given by \eqref{eq:shape} (\hyperref[th:single]{Theorem~\ref*{th:single}}).\\
A matrix family on a smooth centre & The family extends over the ambient hypersurface and its stable cofiber gains only a Thom suspension (\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}).\\
Several spectra on a common cubic & Products of regular endomorphisms realize the wedge of any chosen subset of their cofibers (\hyperref[cor:oneambient]{Corollary~\ref*{cor:oneambient}}).\\
A finite poset of such spectra & A diagram retract realized by commuting regular endomorphisms and closed coordinate inclusions (\hyperref[th:diag]{Theorem~\ref*{th:diag}}).\\\bottomrule
\end{tabularx}\end{center}

\begin{theorem}\label{th:single}
Let $k$ be perfect and $E\in\SH(k)^c$ with $M(E)=0$. There exist a smooth geometrically rational factorial affine cubic hypersurface $H/k$ with a $k$-point and a regular endomorphism $F$ such that $M(F)$ is the identity and a common simplicial suspension of $E$ is a retract of
\[
                C=\cof\big(\Sigma^\infty F_+:\Sigma^\infty H_+\longrightarrow\Sigma^\infty H_+\big).
\]
One may arrange that $F$ is polynomially homotopic to the identity over a finite multiquadratic extension. There are common integers $s,b$ and, at each ordering $v$ supporting $E$, an odd integer $N_v>1$, constant on the pieces of a finite clopen partition, such that
\begin{equation}
 C_v\simeq \Sigma^s\left(S/N_v\ \vee\ \Sigma^b E_v\ \vee\ \Sigma^{b+1}E_v\right).
 \label{eq:shape}
\end{equation}
Here the primes dividing $N_v$ are precisely the primes supporting $E_v$. All other stalks vanish. For a number field, $N_v$ may be any positive odd annihilator of $\mathrm{id}_{E_v}$, with additional prime support in \eqref{eq:shape} precisely if it is introduced into $N_v$. If $k$ admits an ordering, hypersurface degree three is the least uniform bound even when only the retract is required.
\end{theorem}
The formula retains all stable attaching maps in $E_v$. For example, over $\mathbb R$ take $E_v=S/3\vee\Sigma^2S/3$. Its two separated torsion groups give a quick obstruction for any quadric, while the cubic construction realizes the entire spectrum as a retract.

\par\Needspace{8\baselineskip}
\begin{question}[Realization without a retract]\label{q:cofiber}
For a perfect field $k$ admitting an ordering, which compact
$E\in\SH(k)$ with $M(E)=0$ are, after simplicial suspension,
the entire cofiber of a regular endomorphism as in
Theorem~\ref{th:single}? In particular, does vanishing of
$[E]$ in $K_0(\SH(k)^c)$ suffice? The class must vanish for
an endomorphism cofiber. The real stalks in \eqref{eq:shape}
exhibit the additional summands that have to be removed.
\end{question}

\section{Extending a map of the central fibre}
Let $B=\A^d_k$ and let a row $q_1,\ldots,q_r$ of polynomials define a smooth closed subscheme $Z\subset B$ of pure codimension $c$. Suppose the normal bundle of $Z$ is trivial and choose a trivialization. We allow redundant generators. Let $M=(m_{ij})$ be a variable $2\times2$ matrix and $w=(w_1,\ldots,w_r)$ a multiplier row. Write
\begin{equation}
 H=\big\{(x,w,M):\textstyle\sum_i q_i(x)w_i+\det M=1\big\},\qquad D=H|_Z=Z\times\A^r\times\SL_2.
 \label{eq:locus}
\end{equation}

\begin{lemma}\label{lem:lift}
A regular family $P:Z\times\SL_2\to\SL_2$ extends to a regular endomorphism $F$ of $H$ over $B$ with the indicated effect on the matrix over $Z$. For any such determinant lift, and $\widehat P=(\operatorname{pr}_Z,P)$, there is a natural stable equivalence
\[
 \cof(\Sigma^\infty F_+)\simeq S^{2c,c}\wedge
            \cof(\Sigma^\infty\widehat P_+).
\]
Over any field extension, a polynomial homotopy of matrix families with specified lifts at the two endpoints extends to a polynomial homotopy of those lifts.
\end{lemma}
\begin{proof}
Lift the four entries of $P$ to polynomials $W(x,M)$. In the polynomial ring the defining ideal of $Z\times\SL_2$ gives an equality
\[
 \det W-1=\sum_i q_i A_i +(\det M-1)B_1.
\]
Then $M'=W$, $w'_i=B_1 w_i-A_i$ define the required morphism by substitution. For a homotopy with parameter $t$, begin with the two interpolated endpoint lifts of the entries and correct by a multiple of $t(t-1)$ to realize the prescribed family. Indeed a polynomial class vanishing at both endpoints is divisible by $t(t-1)$ over any coefficient ring. Interpolate the endpoint coefficients $A_i,B_1$ similarly. The remaining polynomial identity error divided by $t(t-1)$ belongs to $(q_1,\ldots,q_r,\det M-1)$ because $t(t-1)$ is a nonzerodivisor in the quotient polynomial ring in $t$. Express that error in the generators and correct the coefficients.

On $B-Z$, projection to $(x,M)$ is a Zariski locally trivial affine-space bundle. Since projection from $(B-Z)\times\A^4$ to $B-Z$ is an equivalence, $F$ is a motivic equivalence there. Over $D$ some partial derivative of $\det M$ is a unit, so $H\to B$ is smooth near $D$. In fact it is smooth everywhere, since some $q_i$ is a unit off $D$. The immersion $D\hookrightarrow H$ has normal bundle pulled back from $Z\hookrightarrow B$. The inverse image of $D$ under $F$ equals $D$ scheme-theoretically, and its map on the pulled-back normal coordinates is the identity. The map of purity cofiber sequences for the complements therefore induces $S^{2c,c}\wedge F|_{D,+}$ on Thom spaces. This naturality follows from deformation to the normal cone for this transverse square \cite[Thm.~2.3.1]{ADO}. Projection of $D$ off the $w$-coordinates is a motivic equivalence compatible with $\widehat P$. Figure~\ref{fig:purity} gives the map of purity sequences. Taking its vertical cofibers kills the left term and identifies the other two cofibers.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=Stealth,every node/.style={inner sep=2pt}]
\node (a) at (0,1.3) {$(H-D)_+$};\node (b) at (3.7,1.3) {$H_+$};
\node (c) at (7.4,1.3) {$S^{2c,c}\!\wedge D_+$};
\node (a1) at (0,0) {$(H-D)_+$};\node (b1) at (3.7,0) {$H_+$};\node (c1) at (7.4,0) {$S^{2c,c}\!\wedge D_+$};
\draw[->] (a)--(b);\draw[->] (b)--(c);\draw[->] (a1)--(b1);\draw[->] (b1)--(c1);
\draw[->] (a)--node[right] {$\simeq$}(a1);\draw[->,ink] (b)--node[right] {$F$}(b1);
\draw[->,ink] (c)--node[right] {$1\wedge F|_D$}(c1);
\end{tikzpicture}
\caption{Purity at the central fibre $D=H|_Z$. The left vertical map is an equivalence because both complements project by affine bundles to the same base up to motivic equivalence. The right map is the identity on normal coordinates. The rows become cofiber sequences on stabilization.}\label{fig:purity}
\end{figure}

When $P(x,I)=I$ the lift can preserve the section $s(x)=(x,I,0)$ of $H\to B$. Subtract $W(x,I)-I$ from $W$ before forming the determinant identity. Having $W(x,I)=I$ gives $\sum_i q_iA_i(x,I)=0$. Subtract $A_i(x,I)$ from each $A_i$. The resulting $F$ preserves $s$. Moreover there is a pointed unstable equivalence
\begin{equation}
   (H,s(0))\simeq S^{2c,c}\wedge Z_+\wedge(\SL_2,I).
   \label{eq:unst}
\end{equation}
Indeed take the total cofiber of the square of sections over $B-Z$ and $B$. The section over $B-Z$ is an equivalence, so taking its cofiber first gives $H/s(B)\simeq(H,s(0))$ by contractibility of $B$. Taking the two horizontal cofibers first gives the Thom suspension of the section $Z_+\to (Z\times\SL_2)_+$ by transverse purity and by projection off $w$. Its cofiber is as displayed. This is the generic-equivalence construction of \cite[Thm.~3.1.1]{ADO} in these coordinates. It is functorial for the section-preserving lifts. In particular, on each component of the centre where the word is independent of $x$, identity of its reduced motive gives identity on the corresponding suspended summand. The pointed lift therefore acts as the identity on the full motive of $H$ whenever all the component words have this property.

The construction permits any prescribed finite disjoint family $Z_j$ of smooth affine hypersurfaces of the same ambient dimension. First pad their ambient dimensions by affine factors. At different rational values $a_j$ of a new coordinate $t$ put $f_j(x)=0$. Their union is the complete intersection
\[
       h(t)=\prod_j(t-a_j)=0,\qquad f(t,x)=\sum_j L_j(t)f_j(x)=0,
\]
where $L_j$ are the Lagrange polynomials for $a_j$. This gives a trivial normal bundle. Every field with an ordering is infinite. Compute these equations by a multiplication circuit. Introduce one graph coordinate for each multiplication and impose its quadratic gate equation, followed by the final affine output rows. The resulting $Z$ is the same scheme in a larger affine space and its normal bundle has gained trivial directions: the triangular gate-error coordinate change identifies the new centre with the old centre times the origin. All $q_i$ now have degree at most two. One may append unused affine coordinates set to zero, so we assume $c\ge2$, and include a redundant multiplication gate to obtain degree exactly three in \eqref{eq:locus}.

The geometric hypersurface is smooth by the lemma. Its open over $B-Z$ is an affine bundle over $(B-Z)\times\A^4$, hence geometrically irreducible and rational. Its complement $D$ has codimension $c$, so this open is dense in every component. Localization and affine-bundle invariance give $\mathrm{CH}^1(H_{\bar k})=0$, since the corresponding group of the open subset $B_{\bar k}-Z_{\bar k}$ of affine space vanishes. Regularity thus gives geometric factoriality, and the same calculation over $k$ gives factoriality of its coordinate ring over $k$. A rational point is given by $M=I$, $w=0$ and any point of $B$.

\section{The real stalks and their realizing endomorphism}
We record the description of the compact kernel in a form that
also identifies its maps \cite[Theorem~1]{Ker}.
\begin{lemma}\label{lem:kernel}
Over a perfect field, real étale realization identifies compact spectra of zero motive with sheaves of finite odd-torsion spectra constant on the pieces of finite clopen partitions of $X_k$. Maps between them are constant on a common finite clopen refinement.
\end{lemma}
\begin{proof}
Bondarko's conservativity on nonorderable fields and on compact $2$-power-torsion spectra \cite[Cor.~2.3.2]{Bon} has two consequences for an object $E$ of the kernel over an orderable field. It gives $E/2=0$ because its identity is killed by four. It gives $E|_{k(i)}=0$ because $k(i)$ is nonorderable. The trace form of $k(i)/k$ is the hyperbolic plane $h=\langle2,-2\rangle$. By the finite étale transfer its action on $E$ factors through the pushforward of that zero restriction \cite{Hoy}. Hence $2$ is invertible on $E$ and $hE=0$. Bachmann's minus-summand identification and integral real étale equivalence \cite[Thm.~35 and Prop.~40]{Bac} now identify $E$ fully faithfully with its real étale realization. For a nonorderable field $E=0$.

Integral real étale realization preserves compactness because $\rho$-local objects are closed under filtered colimits. On the Stone space $X_k$, clopen extensions by zero of the sphere form compact generators: mapping out evaluates on a clopen and every clopen covering refines to a finite disjoint partition. Sections of a constant sheaf there are filtered colimits of finite products over partitions. Thus a map between finite constant values is represented on a finite refinement, as is any idempotent. Taking cofibers and retracts identifies the compact sheaves with the stated finite locally constant ones. Since doubling is invertible on each finite stalk of $E$, its integral homology has zero free rank, hence it vanishes rationally. Compactness on rationalization and cancellation of the two-part give an odd annihilator of each finite stalk.

Conversely for any finite odd-torsion spectrum $T$ take the constant motivic spectrum with this value and project by $1-h/2$. Its motive vanishes since $h$ has rank two, and its real stalk at every ordering is $T$ since $h$ has signature zero. On this compact summand the commuting idempotents $(1\pm\langle a\rangle)/2$ select the sign clopens of $a\in k^\times$. These clopens generate the Harrison topology. Any clopen is a finite Boolean combination of them, so splitting idempotents and taking finite sums realizes the prescribed sheaf.
\end{proof}

For $a\in k^\times$ over an orderable field, conjugation by $D_a=\operatorname{diag}(a,1)$ on $\SL_2$ has real circle degree $\operatorname{sgn}(a)$. This follows by deforming a positive $a$ to $1$ and a negative $a$ to $-1$ on real points. More intrinsically its stable motivic degree is $\langle a\rangle$, because first-column projection identifies $\SL_2$ with $\A^2-0$ through a locally trivial affine-line bundle and sends the conjugation to $\operatorname{diag}(1,a^{-1})$. Products of matrix words add degrees, and pointwise inverses negate them. Over an extension containing the square roots of all conjugating entries, each conjugation becomes conjugation by an element of $\SL_2$ which is a product of elementary matrices. It is polynomially homotopic to the identity by scaling their elementary entries. A word whose signed number of factors is one therefore becomes polynomially homotopic to $g\mapsto g$.

For one part of a sign partition take signs $\epsilon_i\in\{1,-1\}$ for nonzero elements $a_i$, $1\le i\le d$, and let $U$ be the set where $\operatorname{sgn}(a_i)=\epsilon_i$ for all $i$. If $N\equiv1\pmod{2^{d+1}}$, consider the Grothendieck--Witt element
\begin{equation}
  \langle1\rangle+
   \frac{N-1}{2^{d+1}}(1-\langle-1\rangle)
                      \prod_{i=1}^d(1+\epsilon_i\langle a_i\rangle).
  \label{eq:sign}
\end{equation}
It has rank one, signature $N$ on $U$, and signature one elsewhere. Expand into a signed sum of one-dimensional forms. The associated product of conjugations and pointwise inverses is regular. It acts by the identity on the integral motive of $\SL_2$: its reduced motive is $\Z(2)[3]$, and the action is the rank of the degree. Equivalently this scalar is unchanged by base change to the splitting field. The identity section splits the unit motive. Over a number field one may instead use an element $a\in k^\times$ negative only at the desired real place (weak approximation in $k^\times$) and the word $g^{(N+1)/2}(D_agD_a^{-1})^{(1-N)/2}$ for any odd $N$.

Choose a finite common sign partition of $X_k$ where $E$ has constant values $E_j$. Every clopen is a Boolean combination of finitely many sign conditions, by compactness. Discard the empty cells and the cells where $E_j=0$. For each remaining $E_j$, some odd integer $e_j$ kills its identity, and we may choose its prime divisors to be exactly the support primes. Indeed finite odd-torsion spectra split into their finitely many primary parts. Each nonzero $p$-part has nonzero mod-$p$ homology and is annihilated by some $p$-power. Choose $N_j$ to be a large power of $e_j$ congruent to $1$ modulo $2^{d+1}$, using that $e_j$ is odd. Over a number field use the individual-place word instead.

After a common suspension each finite spectrum $E_j$ is the reduced suspension spectrum of a connected finite pointed CW complex: suspend finitely many stable attaching maps until they are represented unstably. Applying Lemma~\ref{lem:regcentre} to these spaces produces smooth affine hypersurfaces $Z_j/\mathbb Q$ whose real loci satisfy
\[
         \Sigma^\infty(Z_j(\R),z_j)\simeq\Sigma^b E_j
\]
for one common $b$. Pad dimensions by affine factors and place these centres in \eqref{eq:locus} after extending to $k$. On the $j$th centre use the word for \eqref{eq:sign} with $U=U_j$. They define a regular family on the disjoint union. These centres and the matrix words at a real closure give the stated stalk computations also at nonarchimedean orderings: the centres come from the real algebraic numbers, and quadratic degrees take the indicated signatures under real étale realization \cite{Bac}. Over real closed extensions the realization of such a base-changed centre agrees with its real realization by the real étale comparison and invariance between real closed fields for these geometric realizations. Explicitly its homotopy type is the scalar extension of the same finite semialgebraic triangulation \cite[Ch.~9]{BCR}.

Apply Lemma~\ref{lem:lift}. Each central word is a motivic equivalence after the multiquadratic extension, and the polynomial homotopy on the disjoint union lifts, taking the identity lift at its final endpoint. Each central word also has integral motive the identity over $k$, so $M(C)=0$ by the formula of the lemma. At $v\in U_j$ the unique nonzero summand in that formula is
\[
   \Sigma^{c+1}\big(\Sigma^\infty Z_j(\R)_+\wedge S/N_j\big)
      \simeq\Sigma^{c+1}\big(S/N_j\vee
                               \Sigma^b (E_j\wedge S/N_j)\big).
\]
The shift $c$ is the real dimension of the normal Thom sphere. The remaining suspension comes from the rotation circle in $\SL_2(\R)$. Since $N_j\operatorname{id}_{E_j}=0$, its cofiber $E_j\wedge S/N_j$ splits as $E_j\vee\Sigma E_j$. The wedge splitting can be chosen separately on the finitely many cells. Indeed the kernel classification makes $C$ locally constant on some finite clopen partition; refine it and choose the stated equivalence at one point of each part, extending constantly. This proves \eqref{eq:shape} and the global retract. For the zero object use the identity on any smooth rational factorial cubic, for example a cubic graph.

Finally a real affine quadric is empty, contractible, homotopy equivalent to a sphere, or has two contractible components: eliminate a linear radical variable or diagonalize the quadratic form. A self-map of such a quadric has odd torsion in the integral homology of its cofiber in at most one degree. On $H_0$ the map of components has torsion-free cokernel. A field admitting an ordering has the constant real étale kernel object $S/p\vee\Sigma^2 S/p$ for every odd prime $p$. Its occurrence as a shifted retract forces odd torsion in at least two degrees at an ordering. The same classification of quadratic forms applies at every real closure by semialgebraic realization. This proves optimality.

\begin{corollary}\label{cor:oneambient}
Given a finite list $E_1,\dots,E_r$ of compact zero-motive spectra over a perfect field, one pointed smooth geometrically rational factorial affine cubic $H$ admits regular pointed self-maps $F_1,\dots,F_r$ with the conclusions of Theorem~\ref{th:single} for their respective inputs. For $i\ne j$ the two composites $F_iF_j$ and $F_jF_i$ are joined over $k$ by a pointed polynomial homotopy. Put $T_i=\Sigma^\infty F_{i,+}$ and $C_i=\cof(T_i)$. For $i\ne j$,
\[
 (T_i-1)(T_j-1)=0.
\]
For each subset $J\subseteq\{1,\dots,r\}$, the regular composite taken in any order satisfies
\[
    \cof\!\left(\prod_{i\in J}T_i\right)\simeq\bigvee_{i\in J}C_i.
\]
The empty composite is the identity. A single finite multiquadratic extension makes every $F_i$ polynomially homotopic to the identity.
\end{corollary}
\begin{proof}
Use a common clopen refinement for the $E_i$ and choose the suspensions of all nonzero stalks together. For each $i$, group its realizing centres into a disjoint union $Z^{(i)}$. Put all these centres at distinct values of the auxiliary coordinate in the same affine base, with one trivialized normal bundle of rank $c$. On $Z^{(i)}$ use the word for $E_i$; on every other centre use the identity. Choose the section-preserving determinant lift $F_i$. When all inputs vanish, all maps may be the identity.

By the natural pointed equivalence \eqref{eq:unst}, $(H,s(0))$ is a wedge of
\[
 H_i=S^{2c,c}\wedge Z^{(i)}_+\wedge(\SL_2,I).
\]
The map $F_i$ acts only on its own wedge summand. Its cofiber is consequently the one calculated in \eqref{eq:shape}, and the wedge splitting can use the same suspension for all $E_i$. For the polynomial homotopy, note that determinant lifts are closed under composition. If the two lifts use $(W,A,B_1)$ and $(W',A',B'_1)$ from Lemma~\ref{lem:lift}, the composite uses
\[
 W\circ W',\qquad A\circ W'+(B_1\circ W')A',\qquad (B_1\circ W')B'_1
\]
with $x$ held fixed. The two orders lift the same family on the centre, since at most one word acts on each component. Lift the constant homotopy of that family with the two composites as prescribed endpoints. The section corrections following \eqref{eq:locus} preserve both endpoints and keep the homotopy pointed. Stabilizing and splitting off the common basepoint gives the block calculation in Figure~\ref{fig:blocks}. On each block the composite uses the corresponding map if the index belongs to $J$, and the identity otherwise. Cofibers preserve finite wedges. Adjoin all the finitely many square roots used in the component words to obtain the simultaneous extension.
\end{proof}

\begin{figure}[htbp]\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcccc@{}}\toprule
Endomorphism & Point summand & First block & Second block & Third block\\\midrule
$T_1$ & $1$ & $t_1$ & $1$ & $1$\\
$T_3$ & $1$ & $1$ & $1$ & $t_3$\\
$T_1T_3$ & $1$ & $t_1$ & $1$ & $t_3$\\\midrule
Cofiber of $T_1T_3$ & $0$ & $C_1$ & $0$ & $C_3$\\\bottomrule
\end{tabular}
\caption{Three inputs on one cubic. Here $t_i$ is the restriction of $T_i$ to the suspension spectrum of $H_i$. The point and the second centre contribute zero to the cofiber of this composite, including at orderings where both selected inputs are supported.}\label{fig:blocks}
\end{figure}

\section{Simultaneous realization of maps and higher coherences}
\begin{theorem}\label{th:diag}
Let $P$ be a finite poset and $\mathcal E:P\to\SH(k)$ a homotopy-coherent diagram of compact objects with zero integral motives over a perfect field. After a common suspension it is a retract in the category of diagrams of the cofiber of a natural endomorphism of the suspension spectra of a strict $P$-diagram of smooth geometrically rational factorial affine cubics. The structure maps are closed coordinate inclusions and the endomorphisms are regular. Each acts as the identity on its integral motive and becomes polynomially homotopic to the identity after adjoining $i$. The construction may use one and the same integral matrix word throughout. The resulting complement in a diagram need not have the form \eqref{eq:shape}.
\end{theorem}
\begin{proof}
Over a nonorderable field the kernel is zero, so a constant cubic with its identity maps suffices. Assume henceforth that $k$ admits an ordering.
A finite diagram in the kernel is locally constant on a common finite clopen partition as a diagram of finite spectra. To see the compatibility on morphisms and higher simplices, note that the category of compact spectral sheaves on the Stone space is the filtered colimit of the finite products of finite spectra over finite clopen partitions with diagonal refinement maps. On objects this is the compact-kernel description. On mapping spaces, sections of a constant spectral sheaf on a clopen are the filtered colimit of the finite products over such refinements, and compact source values preserve these filtered colimits. Localizing to spectra of odd torsion retains this description. Since the nerve of $P$ has finitely many nondegenerate simplices, a coherent $P$-diagram factors up to equivalence through one stage. For example, model the filtered colimit by the ordinary filtered colimit of quasicategories, where the inner horn lifting condition and equivalence of such colimits are tested on finite simplicial sets. Denote the resulting diagrams on cells by $E_j$ and take their pointwise wedge $E^{\rm all}$. All these coherent diagrams are compact in $\operatorname{Fun}(P,\mathrm{Sp})$. Indeed maps of diagrams are the end over the twisted-arrow category of $P$ of the maps between evaluations. The nerve of this finite poset is finite, so this homotopy limit commutes with filtered colimits of mapping spectra. Rationalization vanishes objectwise. By compactness, some positive integer annihilates the identity of $E^{\rm all}$ in the diagram category; since doubling is invertible, choose this integer $N$ odd.

After a common suspension $E^{\rm all}$ is the reduced suspension spectrum of a coherent diagram $T$ of connected finite pointed complexes. Explicitly, the stable category of finite spectra is the filtered colimit of finite pointed CW types under suspension: stable maps and their homotopy groups are computed by iterating suspension, and a finite cell spectrum is represented after a finite suspension. Compact spectra have finite CW representatives after suspension (in the retract formulation one can equivalently use the vanishing of the reduced finiteness obstruction for simply connected retracts). A finite simplicial indexing nerve factors through one stage as above. Suspend further for connectivity.

We construct the required centres in a common set of coordinates. Represent $T$ by a nested diagram of finite simplicial complexes $K_t$ on one vertex set $V$, allowing absent vertices. For completeness, proceed in a linear extension of $P$, adjoining a common least basepoint. The union of preceding subcomplexes over the strict predecessors of $t$ models their homotopy colimit when their latching maps are cofibrations and each face has a first index. The coherent cone gives a map from this union to a finite model for $T_t$. After common subdivision, attach its simplicial mapping cylinder with fresh vertices off the source. Its new faces first appear at $t$. This makes the next latching map an inclusion, and the universal property of the homotopy colimit gives an equivalent diagram with the prescribed coherences. Barycentric subdivision preserves the first index by assigning a chain the index of its largest face.

Give each vertex a block $x_i\in\mathbb A^a$ for $a\ge2$. At stage $t$ use the monomials
\[
 r_{A,\nu}(x)=\prod_{i\notin A}x_{i,\nu_i},
 \qquad A\in K_t,\quad 1\le\nu_i\le a .
\]
Their nonvanishing opens cover precisely the complement $U_t$ where the set of zero blocks is a face of $K_t$. The smooth hypersurface
\[
 Z_t=\{\textstyle\sum_{A,\nu}r_{A,\nu}(x)y_{A,\nu}=1\}
\]
projects there by a locally trivial affine bundle. On passing to a larger stage set all newly available multipliers to zero. These coordinate inclusions realize the inclusions of the opens. The real $U_t$ is the polyhedral product for $(\mathbb R^a,\mathbb R^a-0)$ on $K_t$. Its stable splitting over vertex subsets is natural in subcomplex inclusions \cite{BBCG}. On the full vertex set the smash polyhedral product is the join of $|K_t|$ and the smash of the punctured blocks, hence gives $\Sigma^{1+(a-1)|V|}|K_t|$ as a summand. Collapsing the suspension of the common basepoint identifies this term naturally with the corresponding reduced suspension. This constructs an algebraic diagram whose real suspension spectra contain a common shift of all of $T$. If $f_t$ is the left side of the displayed equation minus one, take the polynomial using every monomial ever admitted at any stage. Setting the absent multipliers to zero restricts it to $f_t$.

Use a single circuit for this polynomial at every stage, with the absent inputs set to zero. Keep all gate coordinates, embed the successive graph centres by the same coordinate inclusions, and append zero coordinates if needed. The lists $q_t$ now have the same length and $q_u|_{B_t}=q_t$. Each closed graph centre is cut out by the gate equations and one final output, giving a normal trivialization compatible with all structure maps. Construct \eqref{eq:locus} at every stage. The inclusions preserve $M,w$ and are transverse to the central immersions since the normal coordinates agree. Use the matrix word for $a=-1,d=N$ independent of the base. Its polynomial lift can be chosen with $A_i=0$ and $B_1$ depending only on $M$ since its determinant differs from one by a multiple of $\det M-1$. The maps commute strictly with the coordinate inclusions. The same applies to a homotopy after adjoining $i$ by working only in the matrix variables.

Lemma~\ref{lem:lift} and the functoriality of deformation to the normal cone now give the cofiber diagram at each ordering as a common suspension of $(Z_t(\R)_+)_{t\in P}\wedge S/N$. Its natural full-vertex summand contains a suspension of $E^{\rm all}\wedge S/N$. The multiplication by $N$ on the entire coherent diagram is null, so this contains $E^{\rm all}$ as a suspended natural retract. On each clopen choose its summand $E_j$ in the defining wedge $E^{\rm all}$. The diagram is defined over $\mathbb Q$, whose ordering is unique. Its compact motive-zero cofibers there become constant real étale sheaves after base change to $k$. Lemma~\ref{lem:kernel} gives full faithfulness on their diagrams. This gives the required natural retract in $\operatorname{Fun}(P,\SH(k))$.
\end{proof}
For $P$ an arrow this realizes every morphism in the kernel by a regular closed coordinate inclusion on the ambient cubics commuting with one polynomial self-map. Projecting and including along the coherent retract recovers the given map. Finite diagrams involving homotopies of composites retain those homotopies in the same sense.

\par\Needspace{8\baselineskip}
\begin{question}[Coherent actions of finite groups]\label{q:actions}
Let a finite group $G$ act homotopy coherently on a compact
$E\in\SH(k)$ with $M(E)=0$. Can a suspension of $E$ be a
retract in $\operatorname{Fun}(BG,\SH(k))$ of the cofiber
of one $G$-equivariant regular self-map of a smooth rational
factorial affine cubic with algebraic $G$-action, the map
inducing the identity on motives? The test case is cyclic
order $\ell$ with nonzero $\ell$-primary real stalks, for an odd
prime $\ell$. Averaging then loses the relevant torsion.
\end{question}

\section{Smooth rationally defined centres with a prescribed real suspension}
\begin{lemma}\label{lem:regcentre}
For any connected finite based CW complex $T$ and any sufficiently large $b$, there is a hypersurface $Z$ smooth over $\mathbb Q$ with pointed real homotopy type $\Sigma^b T$. For a finite list the shift may be chosen jointly.
\end{lemma}
\begin{proof}
Choose a finite simplicial model of $T$, and take a compact smooth regular neighbourhood of a linear embedding in a high-dimensional Euclidean space. Its interior is homotopy equivalent to $T$. Inside a coordinate chart of the boundary of a ball, push the interior of the neighbourhood slightly into a collar using a positive boundary-defining function. This gives a smooth proper codimension-one embedding in the ball, transverse at the boundary. Calcut and King's relative algebraization of such hypersurfaces \cite[Lemmas~2--3]{CK} gives a regular polynomial zero set in Euclidean space diffeomorphic to the interior. We give the coefficient argument since the field of definition matters here.

In the algebraic model of the end in their Lemma~2 the compact hypersurfaces $p_\alpha=0$ have positive definite highest forms after a perturbation by $\epsilon\|z\|^{2k}$. At each marked crossing of the forest choose a nearby rational marked point. Approximate each polynomial by one with rational coefficients and interpolate its values at its designated marked points to zero. Indeed affine linear factors separate these points with bounded coefficients as they vary in small disjoint balls. Multiplying the original equations first by $(1+\|z\|^2)^j$ makes the degrees of the interpolation corrections lower than those of the highest forms. The small corrections preserve transversality and compact isotopy and the forest edges may be adjusted in their crossing balls. Put $p=\prod_\alpha p_\alpha$ and $r=\prod_e\|z-z_e\|^2$ with these rational points. The positive parameters in Calcut and King's construction satisfy strict inequalities, so the coefficient choices can be made rational. More explicitly their equation is $g(z,t)=p(z)^2+bt^2-2ctr(z)$ with $b=c\epsilon$. Choose $\epsilon$ and then $c$ rational satisfying their inequalities. In their notation the end polynomial is $P(x,s)=g^*(x,1,s)$ for the homogenization $g^*$. Increasing $\deg p$ beyond the number of marked points and using its definite leading form ensures the only zero at $s=0$ is the origin. On $g=0$ the bound $p^2\le2ct r$ for $t>0$ forces $t\ge C\|z\|^2$ for large $\|z\|$. Thus $(x,s)=(z/t,1/t)$ for $t\ge1$ stays bounded, and their regularity on the branch $0<t<1$ gives a regular rational end at large radius.

For the compact approximation in their Lemma~3, take a smooth defining function equal to this end polynomial off a ball, as in that lemma (on the regular end two defining functions differ by a nowhere-zero smooth factor). The required weighted $C^1$ precision for its compactly supported difference $v$ from $P$ is $\epsilon(1+\|x\|^2)^{-k}$, for a sufficiently large $k$ fixed by the end estimate there. Transfer $(1+\|x\|^2)^{k+1}v$ to the stereographic sphere, extending by zero at infinity. Approximation in $C^1$ on this compact sphere can use rational polynomial coefficients by polynomial approximation followed by coefficient approximation. Pull back in rational stereographic coordinates and divide by the weight. The stereographic derivatives are bounded, so sufficient precision gives the required weighted estimate. Clearing the positive denominator gives $f\in\mathbb Q[x]$ with regular real zero locus of the prescribed diffeomorphism type. With empty boundary the same compact approximation uses the constant end polynomial.

Put $h=f^2+\sum_j(\partial_j f)^2$ and $G=f+(ha-1)b'$ for two new variables $a,b'$. On $h=0$, $\partial_{b'}G=-1$. On $h\ne0$ the change $u=ha-1$ identifies $G$ with $f+ub'$, whose singular zero would force $u=b'=f=df=0$ and therefore $h=0$. The zero fibre of $G$ is smooth over $\mathbb Q$. On real points $h>0$ everywhere, so this same coordinate change is global.

For a regular real zero set $A=f^{-1}(0)$ containing a point $a_0$, the hypersurface $W=\{f+uv=0\}$ has pointed homotopy type $\Sigma(A,a_0)$. Indeed its projection to $u$ has section $(a_0,u,0)$, an equivalence over $u\ne0$ since the fiber is then affine space. The central fibre $A\times\mathbb R$ has normal line trivialized by $du$; the section meets it transversely. Taking the total homotopy cofiber of the square of sections over $\mathbb R^*$ and $\mathbb R$ gives $(W,(a_0,0,0))$ vertically and the cofiber of $S^1\to S^1\wedge A_+$ horizontally, by tubular neighbourhoods. This is the required suspension. Appending further split terms $u_iv_i$ preserves smoothness and raises the suspension by one each time. This proves the lemma.
\end{proof}

\end{document}